\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Connecting maps and extensions]{Simultaneous Realization of Connecting Homomorphisms and Extensions by Subgroup Arrangements}
\author{Fangkai Cai}
\begin{document}
\begin{abstract}
We study the connecting homomorphisms and cohomology extensions arising from arrangements of $n\ge2$ subgroups of finite abelian groups.
We prove that prescribed homomorphisms $f_0,\ldots,f_{n-2}$ can be realized simultaneously as connecting homomorphisms if and only if $f_{n-2}$ is surjective.
We can fix the coarse arrangement before choosing the maps and prescribe the extension classes independently in each degree.
\end{abstract}
\maketitle

\section{Subgroup arrangements and the simultaneous realization theorem}\label{sec:main}

Let $n\ge2$ and let $N_1,\ldots,N_n$ be subgroups of an abelian group $G$. The index set is $I=\{1,\ldots,n\}$. For each nonempty subset $S\subseteq I$, define the subgroup on $S$ by
\[
  \mathcal N(S)=N_S=\sum_{i\in S}N_i .
\]
The cochain complex of this diagram of subgroups is described by Maszczyk~\cite[Section~2.2, equations~(11)--(13)]{Mas}.
When all the $N_i$ lie in a common distributive sublattice of the subgroup lattice of $G$, the cohomology of the diagram vanishes in positive degrees, so pairwise compatible cosets of the $N_i$ have a common representative
\cite[Theorem~2, Corollary~5]{Mas}.

All diagrams are indexed by the nonempty subsets of $I$ and are covariant with respect to inclusion. For a diagram of abelian groups $\mathcal D$, write $\rho_{S,T}$ for the structure map from $\mathcal D(S)$ to $\mathcal D(T)$ when $\varnothing\ne S\subseteq T\subseteq I$. In nonnegative degrees, the cochain groups $C^q(\mathcal D)$ and the differential $d$ are defined by
\begin{equation}\label{eq:cochains}
\begin{aligned}
 C^q(\mathcal D)&=\bigoplus_{|S|=q+1}\mathcal D(S),\\
 (dx)_T&=\sum_{j=0}^{q+1}(-1)^j
 \rho_{T\setminus\{t_j\},T}\bigl(x_{T\setminus\{t_j\}}\bigr),
 \qquad T=\{t_0<\cdots<t_{q+1}\}.
\end{aligned}
\end{equation}
The cochain groups in negative degrees are zero by definition. A direct computation gives $d^2=0$, so $d$ is a differential. Denote the groups of closed cochains and the cohomology groups by $Z^q(\mathcal D)$ and $H^q(\mathcal D)$, respectively.
The cohomology of the constant diagram $\underline M$ is concentrated in degree zero, where $H^0(\underline M)=M$.

For a diagram $\mathcal D$ of subgroups of an abelian group with inclusions as structure maps, the image of $d:C^{n-2}(\mathcal D)\to C^{n-1}(\mathcal D)$ is the sum of the subgroups $\mathcal D(I\setminus\{i\})$ for $i\in I$. Thus
\begin{equation}\label{eq:top}
 H^{n-1}(\mathcal D)=
 \mathcal D(I)\Big/\sum_{i\in I}\mathcal D(I\setminus\{i\}).
\end{equation}

We call $(G;(N_i)_{i\in I})$ a subgroup arrangement. Let $p:G\twoheadrightarrow\bar G$ have kernel $A$, and write $\bar N_i=p(N_i)$.
We call $(\bar G;(\bar N_i)_{i\in I})$ the coarse arrangement and $(G;(N_i)_{i\in I})$ its fine arrangement.
For each nonempty $S\subseteq I$, the quotient diagram $\bar{\mathcal N}$ has value
$$
 \bar N_S=\sum_{i\in S}\bar N_i=p(N_S).
$$
The kernel diagram $\mathcal A$ has value $A\cap N_S$ at $S$.
The inclusions $\iota:A\cap N_S\hookrightarrow N_S$ and the restrictions of $p$ give a short exact sequence of diagrams
\begin{equation}\label{eq:diagrams}
 0\longrightarrow\mathcal A\xrightarrow{\iota}\mathcal N
 \xrightarrow{p}\bar{\mathcal N}\longrightarrow0.
\end{equation}
Taking direct sums over $|S|=q+1$ in each degree $q$ gives a short exact sequence of cochain complexes. The connecting homomorphisms are
\[
 \delta_q:H^q(\bar{\mathcal N})\longrightarrow H^{q+1}(\mathcal A).
\]
For $x\in Z^q(\bar{\mathcal N})$, choose $y\in C^q(\mathcal N)$ such that $py=x$. Then $\delta_q[x]=[\iota^{-1}dy]$.

Now fix a diagram $\mathcal A=(A_S)$ of subgroups of $A$ with inclusions as structure maps. Write $A_i=A_{\{i\}}$.
For $0\le q\le n-2$, let $V_q$ be an abelian group and $f_q:V_q\to H^{q+1}(\mathcal A)$ a homomorphism.
Can we choose a single arrangement with kernel diagram $\mathcal A$ so that all the $f_q$ occur as connecting homomorphisms?

Suppose we have such an arrangement, with isomorphisms $\theta_q:V_q\xrightarrow{\sim}H^q(\bar{\mathcal N})$ satisfying $\delta_q\theta_q=f_q$.
Let $D_q=H^q(\mathcal A)/\im f_{q-1}$, where $\im f_{-1}=0$.
For each $0\le q\le n-2$, the long exact sequence gives
\begin{equation}\label{eq:induced}
 0\longrightarrow D_q\xrightarrow{\lambda_q}H^q(\mathcal N)
 \xrightarrow{\mu_q}\ker f_q\longrightarrow0,
\end{equation}
where $\lambda_q$ is induced by $\iota_*$ and $\mu_q=\theta_q^{-1}p_*$.
We also ask whether we can prescribe the class of~\eqref{eq:induced} independently in each degree.
Throughout, an equivalence of extensions must induce the identity at both ends~\cite[Tag~010J]{Stacks}.

\begin{theorem}\label{thm:main}
Let $I=\{1,\ldots,n\}$, where $n\ge2$, and let $A,V_0,\ldots,V_{n-2}$ be finite abelian groups.
For each nonempty $S\subseteq I$, fix a subgroup $A_S\le A$.
Suppose $A_S\le A_T$ whenever $\varnothing\ne S\subseteq T\subseteq I$, and write $\mathcal A=(A_S)$.
For each $0\le q\le n-2$, let $f_q:V_q\to H^{q+1}(\mathcal A)$ be a homomorphism.

\begin{enumerate}
\item[\textup{(i)}] \textup{Connecting homomorphisms.}
Suppose $f_{n-2}$ is surjective. Then there exists an exact sequence of finite abelian groups
$$
 0\longrightarrow A\longrightarrow G\xrightarrow{p}\bar G\longrightarrow0
$$
in which $G$ has subgroups $N_1,\ldots,N_n$ satisfying
$$
 A\cap N_S=A_S\qquad(\varnothing\ne S\subseteq I).
$$
Write $\bar N_i=p(N_i)$. For each $0\le q\le n-2$ there exists an isomorphism $\theta_q:V_q\xrightarrow{\sim}H^q(\bar{\mathcal N})$ such that
$$
 \delta_q\theta_q=f_q.
$$
We say that this arrangement realizes the maps $f_q$. Conversely, if such an arrangement exists, then $f_{n-2}$ is surjective.

\item[\textup{(ii)}] \textup{Extension classes.}
Suppose $f_{n-2}$ is surjective. Let $D_0=H^0(\mathcal A)$ and $D_q=H^q(\mathcal A)/\im f_{q-1}$ for $1\le q\le n-2$.
For each $0\le q\le n-2$, let
\begin{equation}\label{eq:given}
 0\longrightarrow D_q\xrightarrow{j_q} E_q
 \xrightarrow{r_q}\ker f_q\longrightarrow0
\end{equation}
be a short exact sequence of abelian groups.
For any such family of extensions, we can choose a single arrangement as in \textup{(i)} and isomorphisms $\varphi_q:E_q\xrightarrow{\sim}H^q(\mathcal N)$ satisfying
$$
 \varphi_q j_q=\lambda_q,\qquad \mu_q\varphi_q=r_q,
$$
where $\lambda_q$ and $\mu_q$ are the maps in~\eqref{eq:induced}.

\item[\textup{(iii)}] \textup{The coarse arrangement.}
We may choose $\bar G$, the subgroups $\bar N_i$ and the isomorphisms $\theta_q$ using only $A$, $\mathcal A$ and the groups $V_q$.
Keeping them fixed, we can realize any maps $f_q$ with $f_{n-2}$ surjective and any extensions~\eqref{eq:given} for those maps.
\end{enumerate}
\end{theorem}

The group $G$, the map $p$ and the subgroups $N_i$ may depend on the maps $f_q$ and the extensions.
Even if $f_{n-2}$ is surjective, we cannot always realize the maps $f_q$ with a given coarse arrangement.
See Proposition~\ref{prop:fixed} and Example~\ref{ex:fixed}.

\section{Generators on nonempty subsets and simplicial chains}\label{sec:aux}

The following construction confines the image of the homomorphism $\psi:W\to G_0$ to the nonempty subsets $S\subseteq I$ containing a fixed nonempty subset $T$. Distinct homomorphisms use independent auxiliary direct-sum factors.

\begin{lemma}\label{lem:face}
Let $G_0,W$ be abelian groups and $\psi:W\to G_0$ a homomorphism, and suppose $\varnothing\ne T\subseteq I$. Set
\[
 D(T,W)=W^T/\operatorname{diag}W
\]
and denote the natural map from coordinate $i$ by $h_i:W\to D(T,W)$. Fix $t_*\in T$ and set, in $G_0\oplus D(T,W)$,
\[
 U_i=
 \begin{cases}
  \{(\psi(w),h_i(w)):w\in W\}, &i=t_*,\\
  0\oplus h_i(W), &i\in T\setminus\{t_*\},\\
  0, &i\notin T .
 \end{cases}
\]
Then for every nonempty subset $S\subseteq I$,
\[
 G_0\cap\sum_{i\in S}U_i=
 \begin{cases}
  \psi(W),&T\subseteq S,\\
  0,&T\not\subseteq S .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Set $w_i=0$ for all $i\in T\setminus S$. The auxiliary coordinate is $\sum_{i\in T}h_i(w_i)$, and by the definition of the quotient,
\[
 \sum_{i\in T}h_i(w_i)=0
 \quad\Longleftrightarrow\quad
 (w_i)_{i\in T}\in\operatorname{diag}W .
\]
Suppose $T\subseteq S$; then the common value can be chosen freely. Otherwise, it must be zero.
\end{proof}

\begin{lemma}\label{lem:contraction}
Let $\mathcal D$ be an increasing diagram of subgroups. If there exists $j\in I$ such that
$\mathcal D(\{j\})=0$ and $\mathcal D(S)=\mathcal D(S\cup\{j\})$ for every nonempty $S$, then $C^\bullet(\mathcal D)$ is contractible.
\end{lemma}

\begin{proof}
Extend cochains by alternation to ordered tuples of indices, taking their value to be zero whenever an index is repeated. For $r>0$, set
$(hx)_{i_0\ldots i_{r-1}}=x_{j i_0\ldots i_{r-1}}$, and in degree zero set $h=0$. Since $\mathcal D(S)=\mathcal D(S\cup\{j\})$ for every nonempty subset $S\subseteq I$, $h$ is well defined. For $J=(i_0,\ldots,i_r)$,
\[
 \begin{aligned}
 (hdx)_J
 &= (dx)_{j i_0\ldots i_r}\\
 &=x_J-\sum_{\nu=0}^{r}(-1)^\nu
   x_{j i_0\ldots\widehat{i_\nu}\ldots i_r}
 =x_J-(dhx)_J.
 \end{aligned}
\]
In degree zero, $(hdx)_i=x_i-x_j=x_i$, so $dh+hd=1$.
\end{proof}

For a nonempty subset $S\subseteq I$, let $C_r(S;V)$ denote the augmented chain group of the simplex with vertex set $S$, and write $\partial$ for the boundary operator. Explicitly,
\begin{equation}\label{eq:chains}
 C_r(S;V)=\bigoplus_{\substack{L\subseteq S\\|L|=r+1}}V[L],
 \qquad
 \partial(v[L])=\sum_{\nu=0}^{r}(-1)^\nu v[L\setminus\{i_\nu\}],
\end{equation}
where $L=\{i_0<\cdots<i_r\}$ and $C_{-1}(S;V)=V[\varnothing]$. We use the simplicial version of the cone operator in~\cite[Section~2.1, p.~121]{Hat}. Choose $o\in S$. For each nonempty subset $L=\{i_0<\cdots<i_r\}$ of $S$, let $P(v[L])=v[o,i_0,\ldots,i_r]$, with the usual alternating signs and value zero if $o\in L$. In degree $-1$, let $P(v[\varnothing])=v[\{o\}]$. Then
$\partial P+P\partial=1$, so every augmented cycle bounds in $S$.

\begin{lemma}\label{lem:cycles}
For $0\le q\le n-2$ and an abelian group $V$, define the diagram of subgroups
\[
 \mathcal Y_q^V(S)=
 \im\bigl(\partial:C_q(S;V)\to C_{q-1}(S;V)\bigr).
\]
Then
\[
 H^a(\mathcal Y_q^V)\cong
 \begin{cases}V,&a=q,\\0,&a\ne q.\end{cases}
\]
The isomorphism from $V$ to $H^q(\mathcal Y_q^V)$ is given by
\begin{equation}\label{eq:theta}
 v\longmapsto [x(v)],\qquad x(v)_T=\partial(v[T])\quad (|T|=q+1).
\end{equation}
\end{lemma}

\begin{proof}
When $q=0$, $\mathcal Y_0^V=\underline V$. For $0\le r<q$, set $\mathcal E_r^V(S)=C_r(S;V)$. By exactness of the augmented chain complex, we have
\[
 0\longrightarrow\mathcal Y_{r+1}^V
 \longrightarrow\mathcal E_r^V
 \xrightarrow{\partial}\mathcal Y_r^V\longrightarrow0.
\]
The middle term is the direct sum of diagrams indexed by the nonempty subsets $L\subseteq I$ of size $r+1$. The diagram corresponding to $L$ takes the value $V[L]$ if $S\supseteq L$, and is zero elsewhere. Since $|L|\le q<n$, we may choose $j\notin L$ and apply Lemma~\ref{lem:contraction}. Thus
\[
 H^0(\mathcal Y_{r+1}^V)=0,\qquad
 H^a(\mathcal Y_r^V)\xrightarrow{\sim}H^{a+1}(\mathcal Y_{r+1}^V)
 \quad(a\ge0).
\]
In degree $r$, lift $\partial(v[T])$ to $v[T]$. On each nonempty subset $U=\{u_0<\cdots<u_{r+1}\}\subseteq I$, its cochain differential is $\sum_\nu(-1)^\nu v[U\setminus\{u_\nu\}]=\partial(v[U])$.
Starting with the constant cochain in degree zero and iterating the connecting isomorphisms above gives~\eqref{eq:theta}.
\end{proof}

\section{Proof of the simultaneous realization theorem}\label{sec:proof}

First fix a representation of the extension class. Suppose that $0\to R\to F\xrightarrow{\pi}V\to0$ is a free presentation and that
$0\to D\xrightarrow{j}E\xrightarrow{r}V\to0$ is exact. Choose $s:F\to E$ such that $rs=\pi$, and use $s|_R=j\beta$ to define $\beta:R\to D$. Then
\begin{equation}\label{eq:extension}
 \frac{D\oplus F}{\{(-\beta(u),u):u\in R\}}
 \xrightarrow{\ \sim\ }E,\qquad [(a,v)]\longmapsto j(a)+s(v).
\end{equation}
Indeed, $rs(F)=V$ ensures surjectivity, while $j(a)+s(v)=0$ is equivalent to the conjunction of $v\in R$ and $a=-\beta(v)$. If $s$ is replaced by $s+j\gamma$, then $\beta$ is replaced by $\beta+\gamma|_R$. This gives the standard representation of the extension class
$\operatorname{Ext}^1_{\mathbb Z}(V,D)=\coker(\operatorname{Hom}(F,D)\to\operatorname{Hom}(R,D))$
\cite[Chapter~3]{Wei}.

\begin{proof}[Construction for Theorem~\ref{thm:main}]
Suppose $f_{n-2}$ is surjective. Choose the extensions~\eqref{eq:given} independently for $0\le q\le n-2$. For each $q$, fix an exact sequence in which $R_q$ and $F_q$ are free abelian groups of finite rank
\[
 0\longrightarrow R_q\longrightarrow F_q\xrightarrow{\pi_q}V_q\longrightarrow0 .
\]

\medskip
\noindent\textbf{Cochain representatives and relations.}
Fix $q$ and write $F=F_q$, $R=R_q$, and $\pi=\pi_q$ for now. Since $F$ is free and $H^{q+1}(\underline A)=0$, we can choose homomorphisms
\[
 \begin{aligned}
 c &: F\longrightarrow Z^{q+1}(\mathcal A),
       & [c(v)]&=f_q\pi(v),\\
 z &: F\longrightarrow C^q(\underline A),
       & dz&=c .
 \end{aligned}
\]
Here we use $\mathcal A\subseteq\underline A$ to identify the cochains on the right-hand side. Set $F'=\pi^{-1}(\ker f_q)$. Then
\[
 0\longrightarrow R\longrightarrow F'\xrightarrow{\pi}\ker f_q\longrightarrow0
\]
is a free presentation, since $F'$ is a subgroup of a free abelian group. For the extension~\eqref{eq:given}, choose a lift $s:F'\to E_q$ satisfying the first identity below, and define $\beta$ by the second:
\[
 r_qs=\pi|_{F'},\qquad s|_R=j_q\beta,\qquad \beta:R\longrightarrow D_q .
\]
Since $c(F')\subseteq d C^q(\mathcal A)$ and $Z^q(\mathcal A)\twoheadrightarrow D_q$, we use the freeness of $F'$ and $R$ to choose, respectively,
\[
 \begin{aligned}
 \xi &:F'\to C^q(\mathcal A), & d\xi&=c|_{F'},\\
 \widehat\beta &:R\to Z^q(\mathcal A),
       &[\widehat\beta(u)]\bmod\im f_{q-1}&=\beta(u).
 \end{aligned}
\]
Set
\begin{equation}\label{eq:b}
 b=\xi|_R+\widehat\beta:R\to C^q(\mathcal A).
\end{equation}
So $db=c|_R$, and thus $z|_R-b$ is a closed cochain in the constant diagram. Let $\widehat C^\bullet(\underline A)$ denote the augmented complex obtained by adjoining, in degree $-1$, the group $A$, with augmentation map $a\mapsto(a)_{i\in I}$. By exactness of this complex and freeness of $R$, we can choose
\begin{equation}\label{eq:g}
 g:R\to\widehat C^{q-1}(\underline A),\qquad
 z|_R=\widehat d g+b .
\end{equation}
In particular, when $q=0$, $g$ has only the component $g_\varnothing:R\to A$. Make these choices for all $q$ and restore the subscript $q$ from now on.

\medskip
\noindent\textbf{The ambient group and its subgroups.}
In the direct sum
\[
 A\oplus\bigoplus_{q=0}^{n-2}\ \bigoplus_{|L|=q}F_q[L]
\]
denote the image of $v\in F_q$ in the summand indexed by $L$ by $u_L(v)$. Impose the relations
\begin{equation}\label{eq:u}
 u_L(r)=-g_{q,L}(r)\qquad(|L|=q,\ r\in R_q)
\end{equation}
Denote the resulting quotient group by $G_0$ and continue to use $u_L$ for the maps into the quotient. Projection onto the free direct summand identifies the subgroup of relations with $\bigoplus_{q,L}R_q[L]$, so
\begin{equation}\label{eq:quotient}
 A\hookrightarrow G_0,\qquad
 G_0/A=\bigoplus_{q=0}^{n-2}\ \bigoplus_{|L|=q} V_q[L].
\end{equation}
Hence $G_0$ is a finite group. Set $m=\exp A$, with the convention that if $A=0$, we take $m=1$. The group $W_q=F_q/mR_q$ is finite because
\[
 0\longrightarrow R_q/mR_q\longrightarrow W_q
 \longrightarrow V_q\longrightarrow0
\]
is exact. For each $T=\{t_0<\cdots<t_q\}$, define
\begin{equation}\label{eq:L}
 L_q(v)_T
 =\sum_{\nu=0}^q(-1)^\nu u_{T\setminus\{t_\nu\}}(v)+z_{q,T}(v),
 \qquad v\in F_q .
\end{equation}
By~\eqref{eq:u}, we have $u_L(mr)=0$ for $r\in R_q$. Since also $mA=0$, it follows that
$\psi_T:W_q\to G_0,\ v+mR_q\mapsto L_q(v)_T$ is well defined.

For each nonempty proper subset $T\subsetneq I$, apply Lemma~\ref{lem:face} separately to the following two homomorphisms
\[
 A_T\hookrightarrow G_0,\qquad
 \psi_T:W_{|T|-1}\longrightarrow G_0 .
\]
Fix $t_*=\min T$ in each case and introduce a separate auxiliary component. Let $G$ be the direct sum of $G_0$ and all the auxiliary factors, and let $N_i$ be the sum of all the subgroups assigned by the lemma to $i$, each denoted by $U_i$. By independence of the auxiliary coordinates,
\begin{equation}\label{eq:sum}
 N_S\cap G_0
 =\sum_{\substack{\varnothing\ne T\subseteq S\\T\ne I}}
 \bigl(A_T+\psi_T(W_{|T|-1})\bigr).
\end{equation}
In particular, $L_q(v)_T\in N_T$. Viewing $L_q$ as a homomorphism $F_q\to C^q(\mathcal N)$, we obtain directly from~\eqref{eq:g}, \eqref{eq:u}, and~\eqref{eq:L} that
\begin{equation}\label{eq:identity}
 \begin{aligned}
 dL_q(v)&=dz_q(v)=c_q(v),\\
 L_q(r)&=-\widehat d g_q(r)+z_q(r)=b_q(r),\qquad r\in R_q .
 \end{aligned}
\end{equation}
In the first identity, each codimension-two term occurs twice with opposite signs. When $q=0$, the second identity uses $u_\varnothing(r)=-g_{0,\varnothing}(r)$.

\medskip
\noindent\textbf{Intersections for nonempty subsets.}
Take $a\in A\cap N_S$. In~\eqref{eq:sum}, all terms from $A_T$ belong to $A_S$. Group the remaining terms by $q=|T|-1$. By~\eqref{eq:quotient}, the groups of terms lie in distinct direct summands of $G_0/A$, so the image of each group is zero.

In the group indexed by $q$, choose preimages $v_T\in F_q$ of the parameters and write $v=\sum_Tv_T[T]\in C_q(S;F_q)$. For the cochain with values in a group of homomorphisms and the corresponding chain, write
$\langle L_q,v\rangle=\sum_T L_q(v_T)_T$. By~\eqref{eq:L},
\[
 \langle L_q,v\rangle\bmod A
 =\partial\bigl((\pi_q)_*v\bigr)=0 .
\]
Fill this augmented cycle in $S$. For each subset $U\subseteq S$ of size $q+2$, lift the coefficient of $[U]$ from $V_q$ to $F_q$. This gives
\[
 v=\partial w+r,\qquad
 w\in C_{q+1}(S;F_q),\quad r\in C_q(S;R_q).
\]
Grouping the terms of the alternating sum by the nonempty subsets $U\subseteq S$ of size $q+2$ and using~\eqref{eq:identity}, we obtain
\begin{equation}\label{eq:intersection}
 \begin{aligned}
 \langle L_q,v\rangle
 &=\langle dL_q,w\rangle+\langle L_q|_{R_q},r\rangle\\
 &=\langle c_q,w\rangle+\langle b_q,r\rangle\in A_S .
 \end{aligned}
\end{equation}
The last step uses the fact that the values of $c_q$ and $b_q$ on each $T\subseteq S$ lie in $A_T\le A_S$. Hence $A\cap N_S\subseteq A_S$.

If $S\ne I$, the reverse inclusion follows from~\eqref{eq:sum}. Let
$J=\sum_{i\in I} A_{I\setminus\{i\}}\subseteq A\cap N_I$. Since $f_{n-2}$ is surjective,~\eqref{eq:top} gives
\[
 A_I/J=H^{n-1}(\mathcal A)=\im f_{n-2} .
\]
For each $a\in A_I$, choose $v\in F_{n-2}$ such that $a-c_{n-2,I}(v)\in J$. By~\eqref{eq:identity},
$c_{n-2,I}(v)=(dL_{n-2}(v))_I\in N_I$, so $a\in N_I$. Thus $A\cap N_S=A_S$ for every nonempty subset $S\subseteq I$.

\medskip
\noindent\textbf{(i) Connecting homomorphisms.}
Take $p:G\to G/A=\bar G$. Project $\bar{\mathcal N}$ onto each auxiliary factor. In Lemma~\ref{lem:face}, the image diagram corresponding to $(T,W)$ is
\[
 S\longmapsto\sum_{i\in S\cap T}h_i(W)\subseteq D(T,W).
\]
The total image is the direct sum of these diagrams. Since $T\ne I$, choosing $j\notin T$ allows us to apply Lemma~\ref{lem:contraction}, so the total image has vanishing cohomology. The kernel diagram of the projection has value at $S$ given by $p(N_S\cap G_0)$. From~\eqref{eq:sum}, \eqref{eq:L}, and $W_q\twoheadrightarrow V_q$, we obtain
\[
 p(N_S\cap G_0)=\bigoplus_{q=0}^{n-2}\mathcal Y_q^{V_q}(S).
\]
Hence the kernel diagram's embedding into $\bar{\mathcal N}$ induces an isomorphism in cohomology across all degrees. By Lemma~\ref{lem:cycles},
\begin{equation}\label{eq:pL}
 \theta_q:V_q\xrightarrow{\sim}H^q(\bar{\mathcal N}),\qquad
 \theta_q(\pi_qv)=[pL_q(v)] .
\end{equation}
Using $L_q(v)$ as a lift, we obtain from~\eqref{eq:identity}
\[
 \delta_q\theta_q(\pi_qv)=[dL_q(v)]=[c_q(v)]=f_q(\pi_qv).
\]

\medskip
\noindent\textbf{(ii) Extension classes.}
Fix $q$ and again use $F',R,\xi,\beta$ to denote the groups and homomorphisms from the first step. By~\eqref{eq:identity}, we can define
\[
 s':F'\longrightarrow H^q(\mathcal N),\qquad
 s'(v)=[L_q(v)-\iota\xi(v)] .
\]
Substituting from~\eqref{eq:pL} and~\eqref{eq:b} gives
\[
 \begin{aligned}
 \mu_qs'(v)&=\theta_q^{-1}[pL_q(v)]=\pi_q(v),\\
 s'(u)&=[\iota(b_q(u)-\xi(u))]
       =[\iota\widehat\beta(u)]=\lambda_q\beta(u),\qquad u\in R .
 \end{aligned}
\]
By~\eqref{eq:extension}, the middle groups of the two extensions are both given by the same quotient group
$(D_q\oplus F')/\{(-\beta(u),u):u\in R\}$. For $a\in D_q$ and $v\in F'$, the resulting isomorphism $\varphi_q:E_q\to H^q(\mathcal N)$ is given by
$$
 \varphi_q(j_q(a)+s(v))=\lambda_q(a)+s'(v).
$$
Taking $v=0$ gives $\varphi_qj_q=\lambda_q$. Since $\mu_q\lambda_q=0$,
$$
 \mu_q\varphi_q(j_q(a)+s(v))=\pi_q(v)=r_q(j_q(a)+s(v)).
$$
Thus the two extensions are equivalent for every $q$.

\medskip
\noindent\textbf{(iii) The coarse arrangement.}
Choose the free presentations of the $V_q$ first. The integer $m=\exp A$, the groups $W_q=F_q/mR_q$ and all auxiliary factors are then fixed.
By~\eqref{eq:quotient}, the map $u_L(v)+A\mapsto\pi_q(v)[L]$ on each summand gives
$$
 G_0/A\cong\bigoplus_{q=0}^{n-2}\ \bigoplus_{|L|=q}V_q[L].
$$
Modulo $A$, the inclusion $A_T\hookrightarrow G_0$ becomes zero. For $|T|=q+1$, formula~\eqref{eq:L} gives
$$
 p\psi_T(v+mR_q)=\partial(\pi_q(v)[T]).
$$
The term $z_{q,T}(v)$ disappears because it belongs to $A$.
These two maps and the fixed auxiliary factors determine each $\bar N_i$ in $\bar G$ by Lemma~\ref{lem:face}.
The same formula determines $pL_q(v)$ on every such $T$, so~\eqref{eq:pL} fixes $\theta_q$ as well.
None of these choices depends on the maps $f_q$ or the extensions~\eqref{eq:given}.
\end{proof}

In particular, taking $E_q=D_q\oplus\ker f_q$ in Theorem~\ref{thm:main}\textup{(ii)} gives a realization in which every sequence~\eqref{eq:induced} splits.

\begin{corollary}\label{cor:linear}
Let $k$ be a field. In Theorem~\ref{thm:main}\textup{(i)}, replace finite abelian groups by finite-dimensional $k$-vector spaces, subgroups by subspaces and homomorphisms by linear maps.
The maps $f_q$ can be realized simultaneously if and only if $f_{n-2}$ is surjective. We may take $G=A\oplus\bar G$.
\end{corollary}
\begin{proof}
In the construction above, take $F_q=W_q=V_q$, $\pi_q=1$, and $R_q=0$, choose $c_q,z_q$ directly on a basis, and extend linearly. In this case, there are no relations in~\eqref{eq:u}, and $A$ is a direct summand of $G$. The second term in~\eqref{eq:intersection} is zero, and the rest of the computation is unchanged.
\end{proof}

\begin{example}\label{ex:two}
Write $C_m=\mathbb Z/m\mathbb Z$. Take $n=2$, $A=\langle a\rangle\cong C_4$, $A_1=A_2=2A$, and $A_{12}=A$, and let the coarse arrangement be $\bar N_1=\bar N_2=\bar G=C_4$. For $\varepsilon\in\{0,1\}$, in the abelian group
\[
 G_\varepsilon=\langle a,x\mid 4a=0,\ 4x=\varepsilon\,2a\rangle
\]
take $N_1=\langle2a,x\rangle$ and $N_2=\langle2a,x+a\rangle$. By~\eqref{eq:extension}, we may regard $A$ as a subgroup of $G_\varepsilon$, and the quotient map is given by $p(x)=1$. Since $4x=4(x+a)\in 2A$, we have $A\cap N_i=2A$, and moreover $N_1+N_2=G_\varepsilon$. Lifting the constant cochain $(1,1)$ of the coarse arrangement to $(x,x+a)$ gives
\[
 \delta_0:C_4\longrightarrow A/2A,\qquad 1\longmapsto a+2A .
\]
For both values of $\varepsilon$, the coarse arrangement and $\delta_0$ are the same. Since $\ker\delta_0=2C_4$ and $2x\in N_1\cap N_2$ maps to its generator,~\eqref{eq:induced} gives
\[
 H^0(\mathcal N)=N_1\cap N_2=\langle 2a,2x\rangle\cong
 \begin{cases}
 C_2\oplus C_2,&\varepsilon=0,\\
 C_4,&\varepsilon=1.
 \end{cases}
\]
Thus the corresponding extensions are split and nonsplit, respectively.
\end{example}

\section{A realization criterion for a fixed coarse arrangement}\label{sec:fixed}

In Theorem~\ref{thm:main}\textup{(iii)}, we choose the coarse arrangement ourselves. We now ask which connecting homomorphisms can be realized when the coarse arrangement is fixed.

Fix finite abelian groups $A,\bar G$, a diagram $\mathcal A=(A_S)$ of subgroups of $A$ with inclusions as structure maps, and subgroups $\bar N_i\le\bar G$.
Choose a finite-rank free presentation
\[
 0\longrightarrow R\longrightarrow F\xrightarrow{\pi}\bar G\longrightarrow0,
 \qquad F_i=\pi^{-1}(\bar N_i).
\]
For homomorphisms $h:R\to A$ and $t_i:F_i\to A$, set
\begin{equation}\label{eq:param}
 \begin{aligned}
 G_h&=(A\oplus F)/\{(-h(r),r):r\in R\},\\
 p[(a,v)]&=\pi(v),\\
 N_i(h,t)&=\{[(a+t_i(v),v)]:a\in A_i,\ v\in F_i\}.
 \end{aligned}
\end{equation}
By the quotient description in~\eqref{eq:extension}, we have $A\hookrightarrow G_h$ and $\ker p=A$, and $G_h$ is finite. For each nonempty subset $S\subseteq I$, define
\begin{equation}\label{eq:relations}
 \begin{aligned}
 L_S&=\ker\left(\bigoplus_{i\in S}F_i\longrightarrow\bar G,\quad
              (v_i)\longmapsto\pi\left(\sum_{i\in S}v_i\right)\right),\\
 \ell_S:L_S&\longrightarrow A,\qquad
 (v_i)\longmapsto h\left(\sum_{i\in S}v_i\right)+\sum_{i\in S}t_i(v_i).
 \end{aligned}
\end{equation}
In $G_h$, the identity $[(0,r)]=[(h(r),0)]$ holds for $r\in R$, so
\begin{equation}\label{eq:exactimage}
 A\cap\sum_{i\in S}N_i(h,t)=\sum_{i\in S}A_i+\ell_S(L_S).
\end{equation}
In particular, the requirement that $A\cap N_i(h,t)=A_i$ is equivalent to $(h+t_i|_R)(R)\subseteq A_i$.

Assume that $\ell_S(L_S)\subseteq A_S$ holds for every nonempty subset $S\subseteq I$. For $x\in Z^q(\bar{\mathcal N})$, choose $v_{S,i}\in F_i$ so that
\[
 x_S=\pi\left(\sum_{i\in S}v_{S,i}\right),\qquad
 v_{S,i}=0\ \text{if }i\notin S .
\]
For $T=\{j_0<\cdots<j_{q+1}\}$, set
\[
 w_{T,i}=\sum_{\nu=0}^{q+1}(-1)^\nu v_{T\setminus\{j_\nu\},i}.
\]
It follows from $\pi(\sum_{i\in T}w_{T,i})=(dx)_T=0$ that $w_T\in L_T$. Define
\begin{equation}\label{eq:Phi}
 \Phi_q(h,t)([x])=
 \bigl[(\ell_T(w_T))_{|T|=q+2}\bigr]\in H^{q+1}(\mathcal A).
\end{equation}
Indeed, take
\[
 y_S=\left[\left(\sum_{i\in S}t_i(v_{S,i}),\ \sum_{i\in S}v_{S,i}\right)\right] .
\]
Then $p y=x$ and $(dy)_T=\ell_T(w_T)$. Thus~\eqref{eq:Phi} gives the composite of the connecting homomorphism for the actual intersection subgroup arrangement with the homomorphism induced by the inclusion of that arrangement into $\mathcal A$, and hence is independent of the choices of decomposition and representative. For fixed $x$, the same choices of $v_{S,i}$ can be used for all parameters, so $\Phi_q$ is additive on the parameters satisfying the inclusion conditions above.

\begin{proposition}\label{prop:fixed}
Let $f_q:H^q(\bar{\mathcal N})\to H^{q+1}(\mathcal A)$ be given for $0\le q\le n-2$. There exists a fine arrangement with the specified coarse arrangement as its quotient, whose intersection subgroup arrangement is $\mathcal A$ and for which $\delta_q=f_q$, if and only if a single choice of $h,(t_i)_i$ satisfies
\begin{align}
 \sum_{i\in S}A_i+\ell_S(L_S)&=A_S
           &&(\varnothing\ne S\subseteq I),\label{eq:facecondition}\\
 \Phi_q(h,t)&=f_q &&(0\le q\le n-2).\label{eq:mapcondition}
\end{align}
If the ambient extension is also given, one may fix a representative $h$ of that extension.
\end{proposition}

\begin{proof}
Sufficiency follows from~\eqref{eq:param}, \eqref{eq:exactimage}, and~\eqref{eq:Phi}. Conversely, suppose that $p:G\to\bar G$ and the subgroups $N_i$ give a realization. Since $F$ is free, choose $s:F\to G$ such that $ps=\pi$. Set $h=s|_R$. Then~\eqref{eq:extension} gives an isomorphism that is the identity on both ends
\[
 G_h\xrightarrow{\sim}G,\qquad [(a,v)]\longmapsto a+s(v).
\]
Each $F_i$ is free, and $p(N_i)=\bar N_i$, so we can choose $s_i:F_i\to N_i$ such that $ps_i=\pi|_{F_i}$. Set $t_i=s_i-s|_{F_i}:F_i\to A$. For any $u\in N_i$, if $\pi(v)=p(u)$, then $v\in F_i$ and $u-s_i(v)\in A_i$. Therefore,
\[
 N_i=A_i+s_i(F_i)=\{a+t_i(v)+s(v):a\in A_i,\ v\in F_i\}.
\]
Under the above isomorphism, this is precisely the subgroup defined in~\eqref{eq:param} as $N_i(h,t)$, so both sets of conditions follow. If a representative $h$ of the same ambient extension has already been chosen, transport the fine arrangement to $G_h$ by an isomorphism that is the identity on both ends, and then take $s(v)=[(0,v)]$.
\end{proof}

The groups $R,F_i,L_S$ are all free abelian groups of finite rank. Since $A$ is finite, there are only finitely many parameter tuples. It suffices to use a basis of each $L_S$ and generators of each $H^q(\bar{\mathcal N})$ to check~\eqref{eq:facecondition} and \eqref{eq:mapcondition}, respectively. Different parameter tuples can yield the same arrangement. This criterion specifies only the subgroups $A_S$ for nonempty subsets $S\subseteq I$ and the connecting homomorphisms, imposing no further restriction on the extension class in~\eqref{eq:induced}.

In the linear case, take $F=\bar G$ and $\pi=1$. Then $R=0$, and after choosing a splitting $G=A\oplus\bar G$, the quotient $N_i/A_i$ is the graph of a map $\bar N_i\to A/A_i$. Choose a linear lift $t_i:\bar N_i\to A$ of this map. From
\[
 L_S=\ker\left(\bigoplus_{i\in S}\bar N_i
                     \xrightarrow{\ \sum\ }\bar N_S\right)
\]
we can rewrite~\eqref{eq:facecondition} as
\[
 \im\left(L_S\longrightarrow A\Big/\sum_{i\in S}A_i,\quad
  (v_i)\longmapsto\left[\sum_{i\in S}t_i(v_i)\right]\right)
 =A_S\Big/\sum_{i\in S}A_i .
\]
In particular,
\begin{equation}\label{eq:dim}
 \dim\left(A_S\Big/\sum_{i\in S} A_i\right)
 \le\sum_{i\in S}\dim\bar N_i-\dim\bar N_S .
\end{equation}

\begin{example}\label{ex:fixed}
Take $n=4$ and $A\ne0$. For $S$ containing $\{1,3\}$ or $\{2,4\}$, set $A_S=A$; otherwise, set $A_S=0$. Then $H^3(\mathcal A)=0$, so every map $f_2:H^2(\bar{\mathcal N})\to H^3(\mathcal A)$ is surjective. However, if the fixed coarse arrangement satisfies $\bar N_1\cap\bar N_3=0$, then $L_{\{1,3\}}=0$, contradicting~\eqref{eq:dim}. This example also applies to finite abelian groups, since injectivity of $p|_{N_i}$ together with $\bar N_1\cap\bar N_3=0$ would imply $A\cap(N_1+N_3)=0$.
\end{example}

\section{Common representatives and lifting obstructions}\label{sec:lift}

We do not assume in this section that the groups are finite. As before, we work with abelian groups, set $Q_S=G/N_S$, and write $ij=\{i,j\}$ for short. Let $\pi_i:G\to G/N_i$ be the quotient map, and set
\[
 K=\im\left(G\xrightarrow{(\pi_i)_i}\prod_i G/N_i\right),\qquad
 K^{(2)}=\{(g_i+N_i)_i:g_j-g_i\in N_{ij}\ \text{for all }i<j\}.
\]
For a nonempty subset $S\subseteq I$, let $K_S$ denote the joint image of $G$ in $\prod_{i\in S}G/N_i$. Then
\[
 K_S\cong G\Big/\bigcap_{i\in S}N_i .
\]
If homomorphisms from $G/N_i$ and $G/N_j$ to an arbitrary group have the same composite on $G$, then that composite factors uniquely through $Q_{ij}$. Two cosets have the same image in $Q_{ij}$ if and only if they intersect, so
\[
 K_{ij}=(G/N_i)\times_{Q_{ij}}(G/N_j).
\]
Thus $K^{(2)}=H^0(Q)$. The short exact sequence $0\to\mathcal N\to\underline G\to Q\to0$ yields the isomorphism
\begin{equation}\label{eq:glue}
 \omega:K^{(2)}/K\xrightarrow{\sim}H^1(\mathcal N),
 \qquad [(g_i+N_i)_i]\longmapsto[(g_j-g_i)_{i<j}].
\end{equation}
The representative on the right-hand side is precisely the difference cochain in~\cite[proof of Corollary~5, (39)--(40)]{Mas}. In particular, when $n=3$,
\[
 \frac{\pi_3(N_1)\cap\pi_3(N_2)}{\pi_3(N_1\cap N_2)}
 \xrightarrow{\sim}K^{(2)}/K,\qquad [z]\longmapsto[(0,0,z)] .
\]
Indeed, after subtracting the joint image of a common representative of the first two components, the third component lies in the numerator. The tuple $(0,0,z)$ belongs to $K$ if and only if $z$ belongs to the denominator.

Equation~\eqref{eq:cochains} also admits an interpretation in terms of a cover. Equip the poset of subgroups with the topology of upward-closed sets and set
$U_L=\{D:L\subseteq D\}$ and $X=\bigcup_iU_{N_i}$.
On $X$, take the compatible families in the diagrams $D\mapsto D$ and $D\mapsto G/D$ as the sections of the sheaves $\mathcal F$ and $\mathcal Q$, respectively~\cite[Theorem~4.2.10]{Cur}. Compatible families can be glued pointwise, and for $L\in X$, a section over $U_L$ is uniquely determined by its value at the least element $L$. Thus
\[
 \bigcap_{i\in S}U_{N_i}=U_{N_S},\qquad
 \mathcal F(U_{N_S})=N_S,\qquad \mathcal Q(U_{N_S})=Q_S.
\]
For the cover $(U_{N_i})_i$, the two ordered \v{C}ech complexes~\cite[Tag~01FI]{Stacks} are $C^\bullet(\mathcal N)$ and $C^\bullet(Q)$, respectively. In particular, $\mathcal Q(X)=K^{(2)}$, and the image of $G\to\mathcal Q(X)$ is $K$. For cellular cohomology with coefficient diagrams on posets, see~\cite{ET}.

Take the quotient $p:G\to\bar G$, use bars to denote the corresponding data for the coarse arrangement, and let
$\rho:K^{(2)}\to\bar K^{(2)}$ be the componentwise projection. Given $\bar a\in\bar K^{(2)}$, we call any element $a\in K^{(2)}$ satisfying $\rho(a)=\bar a$ a compatible lift. Set $\mathcal B(S)=A/A_S$. The identities $p^{-1}(\bar N_S)=A+N_S$ and $A\cap N_S=A_S$ give the natural short exact sequence
\[
 0\longrightarrow\mathcal B(S)\xrightarrow{\alpha_S}Q_S
 \longrightarrow\bar Q_S\longrightarrow0,\qquad
 \alpha_S(a+A_S)=a+N_S.
\]
Write
\[
 \partial_A:H^1(\mathcal B)\xrightarrow{\sim}H^2(\mathcal A)
\]
for the connecting isomorphism of $0\to\mathcal A\to\underline A\to\mathcal B\to0$.

\begin{proposition}\label{prop:lift}
Suppose $\bar a=(\bar g_i+\bar N_i)_i\in\bar K^{(2)}$ and choose $g_i\in G$ such that $p(g_i)=\bar g_i$. Via $\alpha_{ij}$, regard $\mathcal B(ij)$ as a subgroup of $Q_{ij}$ and set
\[
 e_{ij}=g_i-g_j+N_{ij}\in\mathcal B(ij).
\]
Then $de=0$, the class $[e]$ depends only on $\bar a$, and
\begin{equation}\label{eq:obstruction}
 \partial_A[e]=\delta_1\bigl(\bar\omega([\bar a])\bigr).
\end{equation}
A compatible lift exists if and only if this class vanishes. If a compatible lift exists, the set of all compatible lifts is a principal homogeneous space for $H^0(\mathcal B)$.
\end{proposition}

\begin{proof}
Compatibility of the coarse tuple gives $g_i-g_j\in A+N_{ij}$, so $e_{ij}$ is well defined. Passing to $Q_{ijk}$ yields $e_{jk}-e_{ik}+e_{ij}=0$. Any change of representatives that leaves $\bar a$ unchanged has the form $g_i'=g_i+a_i+n_i$, where $a_i\in A,n_i\in N_i$, and gives $e'=e-d(a_i+A_i)_i$.

For each $i<j$, select $\widetilde e_{ij}\in A$ as a representative of $e_{ij}$. Then
\[
 y_{ij}=g_j-g_i+\widetilde e_{ij}\in N_{ij},\qquad
 p(y_{ij})=\bar g_j-\bar g_i,\qquad dy=d\widetilde e .
\]
This gives~\eqref{eq:obstruction}. Each componentwise lift can be written uniquely as $(g_i+b_i+N_i)_i$, where $b_i\in A/A_i$ and any representative of the coset may be used in the sum. The compatibility condition is
\[
 (db)_{ij}=b_j-b_i=e_{ij}\quad\text{in } A/A_{ij}\quad(i<j).
\]
Hence, a solution exists precisely when $[e]=0$, and in that case, the solution set forms a coset of $\ker d^0=H^0(\mathcal B)$.

Explicitly, if $v\in C^1(\mathcal A)$ satisfies $dv=d\widetilde e$, then $h=\widetilde e-v$ is a cocycle in the constant diagram $\underline A$. Fix $o\in I$, extend $h$ by alternation, and set
\[
 \widetilde b_i=h_{oi},\qquad
 \widetilde b_j-\widetilde b_i=h_{oj}-h_{oi}=h_{ij}.
\]
Thus $b_i=\widetilde b_i+A_i$ gives a solution.
\end{proof}

By the surjectivity of~\eqref{eq:glue} and the exactness of~\eqref{eq:diagrams}, the subgroup of all lifting obstructions is
\[
 \im\delta_1=\ker\bigl(H^2(\mathcal A)\to H^2(\mathcal N)\bigr).
\]
In particular, if $a'\in K^{(2)}$ satisfies only $p_*\omega([a'])=\bar\omega([\bar a])$,
then $\bar a-\rho(a')\in\bar K$. Choose $g\in G$ such that $(\bar\pi_i p(g))_i=\bar a-\rho(a')$. It follows that
$\rho(a'+(\pi_i(g))_i)=\bar a$.

\begin{example}\label{ex:three}
On $G=k^3$, take the quotient maps
\[
 (x,y,z)\longmapsto(x,z),\qquad
 (x,y,z)\longmapsto(y,z),\qquad
 (x,y,z)\longmapsto(x+y,z+\lambda x),
\]
where $k$ is a field, $\lambda\in k$, and $A$ is the $z$-axis. The three kernels of the coarse arrangement are $k(0,1),k(1,0),k(1,-1)$, in that order, and the sum of any two is $k^2$. Taking the bases in this order gives the complex
\[
 k^3\xrightarrow{d^0}(k^2)^3\xrightarrow{d^1}k^2,
 \qquad
 \begin{aligned}
  d^0(s,t,r)&=((t,-s),(r,-r-s),(r-t,-r)),\\
  d^1(u)&=u_{23}-u_{13}+u_{12}.
 \end{aligned}
\]
Since $d^0$ is injective and $d^1$ is surjective, $\dim H^1(\bar{\mathcal N})=(6-2)-3=1$. Write $u_{ij}=(u_{ij}^x,u_{ij}^y)$ and set
\[
 \ell(u)=u_{13}^x+u_{13}^y-u_{12}^y.
\]
Then $\ell d^0=0$, and $\ell$ takes the value $1$ on the closed cochain $((0,0),(1,0),(1,0))$, so it induces an isomorphism $H^1(\bar{\mathcal N})\to k$, again denoted by $\ell$. The coarse tuple $(a,b,c)$ is always pairwise compatible. Choosing representatives $(a,0),(0,b),(c,0)$, we obtain from~\eqref{eq:glue}
\[
 \ell\bigl(\bar\omega([(a,b,c)])\bigr)
 =\ell\bigl((-a,b),(c-a,0),(c,-b)\bigr)=c-a-b .
\]

The compatibility conditions for the componentwise lifts $(a,s),(b,t),(c,u)$ are
\[
 \begin{aligned}
  (1,2)&\quad t-s=0,\\
  (1,3)&\quad u-s=\lambda a,\\
  (2,3)&\quad u-t=\lambda(c-b).
 \end{aligned}
\]
Thus a compatible lift exists if and only if $\lambda(c-a-b)=0$, and the coarse tuple has a common representative if and only if $c=a+b$. For example, $(0,0,1)$ has no common representative, but it has a compatible lift when $\lambda=0$ and no compatible lift when $\lambda=1$.
The three kernels are generated by $(0,1,0),(1,0,0),(1,-1,-\lambda)$, respectively, so $A_{ij}=0$ for every pair, whereas
\[
 H^2(\mathcal A)=A_{123}=
 \begin{cases}0,&\lambda=0,\\ A,&\lambda\ne0.\end{cases}
\]
When $\lambda\ne0$, take $g_1=(a,0,0)$, $g_2=(0,b,0)$, and $g_3=(c,0,-\lambda c)$. Identifying $A$ with $k$ gives
\[
 (e_{12},e_{13},e_{23})=(0,\lambda a,\lambda(c-b)),\qquad
 (d\widetilde e)_{123}=\lambda(c-a-b).
\]
By~\eqref{eq:obstruction}, $\delta_1$ is multiplication by $\lambda$ in the coordinates above.
\end{example}

\begin{remark}[Common representatives for arbitrary groups]\label{rem:nonabelian}
For an arbitrary group $G$ and normal subgroups $N_i$, use multiplicative notation. Let $K$ still denote the joint image, and define $K^{(2)}$ by requiring each pair of components to agree in $G/(N_iN_j)$. Set
\[
 Z=\left\{(u_{ij})\in\prod_{i,j\in I}N_iN_j:
 u_{ii}=1,\ u_{jk}u_{ij}=u_{ik}\quad(i,j,k\in I)\right\}.
\]
The group $B=\prod_i N_i$ acts by the rule $(b\cdot u)_{ij}=b_j u_{ij}b_i^{-1}$ on $Z$. In this setting,~\eqref{eq:glue} has a version for pointed sets
\[
 \{aK:a\in K^{(2)}\}\xrightarrow{\sim} B\backslash Z,\qquad
 aK\longmapsto[(g_jg_i^{-1})_{i,j\in I}],\quad a=(g_iN_i)_i .
\]
Changing the representatives $g_i$ corresponds to the action of $B$, while right-multiplying all representatives by the same element $g\in G$ leaves all the differences unchanged. If two families yield the same differences, then $g_j^{-1}g'_j=g_i^{-1}g'_i$, so the two families of representatives differ by a common right factor. For any $u\in Z$, fix $o\in I$ and take $g_i=u_{oi}$ to obtain a preimage.

For example, take $k=\mathbf F_5$ and let $G$ consist of polynomial triples $(a,b,c)$ with $\deg a,\deg b\le1$ and $\deg c\le2$, with multiplication given by
\[
 (a,b,c)(a',b',c')=(a+a',b+b',c+c'+ab').
\]
Take evaluation at the four points $0,1,2,3$ as the quotient maps. Linear interpolation shows that $K^{(2)}$ is the direct product of the four evaluation groups. Conjugation by $(t^3,0,0)_{t=0}^3$ sends the constant tuple $(0,1,0)_{t=0}^3\in K$ to a tuple whose third coordinate is $(t^3)_{t=0}^3$. If a polynomial of degree at most two agreed with $t^3$ at these four points, their difference would be a cubic polynomial with four distinct roots, a contradiction. Thus $K$ need not be normal in $K^{(2)}$.
\end{remark}

\section{Connecting homomorphisms and extension classes for fixed data}\label{sec:examples}

\subsection{An arbitrary homomorphism on four labels}

In Example~\ref{ex:three}, the obstruction group varies with the parameters. We now fix the coarse arrangement and all $A_S$ so that the connecting homomorphism ranges over the entire prescribed group of homomorphisms.

\begin{proposition}\label{prop:four}
Let $A,V$ be finite abelian groups. There is a coarse arrangement on four labels such that $H^1(\bar{\mathcal N})\cong V$. Define $A_S$ for each nonempty subset $S\subseteq I$ as in Example~\ref{ex:fixed}. Then $H^2(\mathcal A)\cong A$. In the same split ambient group, the fine arrangement can be chosen so that $\delta_1$, under the fixed identifications above, equals any prescribed $f:V\to A$. The same holds for finite-dimensional vector spaces over an arbitrary field.
\end{proposition}

\begin{proof}
Let $G=A^3\oplus V^2$, embed $A$ as the first summand, and let $p$ be the projection that drops that summand. For $b,c\in A$ and $u,w\in V$, set
\[
 \begin{aligned}
 N_1&=\{(0,b,0,u,0)\},&
 N_2&=\{(0,0,c,0,w)\},\\
 N_3&=\{(b+f(u),b,0,u,0)\},&
 N_4&=\{(c,0,c,w,w)\}.
 \end{aligned}
\]
The coarse kernels are independent of $f$, and $A_i=0$. In the pairs $13$ and $24$, respectively, setting $u=0$ and $w=0$ and taking differences gives $A_{13}=A_{24}=A$. In the remaining four pairs, the coarse kernels intersect trivially, so $A_{ij}=0$ holds for those pairs. Each three-element subset of $I$ contains either $13$ or $24$.

For $(E,F,X,Y)\in A^2\oplus V^2$, the four coarse quotient maps can be written, respectively, as
\[
 (F,Y),\qquad(E,X),\qquad(F,Y),\qquad(E,X-Y).
\]
All four common quotients along the edges of the quadrilateral are zero. The diagonal $13$ requires the first and third entries to agree, while $24$ requires the first coordinates of the second and fourth entries to agree. Thus the compatible tuples are exactly those of the form
\[
 ((F,Y),(E,X),(F,Y),(E,D)),\qquad t=D-X+Y\in V .
\]
Subtracting the joint image of $(E,F,X,Y)$ leaves only $(0,t)$ in the fourth entry. A common representative of a tuple whose first two entries are both zero must itself be zero, so $t$ gives the identification $H^1(\bar{\mathcal N})\cong V$ described by~\eqref{eq:glue}.

$\mathcal B(S)=A$ for singletons and for $S=12,23,34,14$. For every other nonempty subset $S\subseteq I$, $\mathcal B(S)=0$. The following composite fixes the coordinates on the target:
\[
 H^2(\mathcal A)\xrightarrow{\partial_A^{-1}}H^1(\mathcal B)
 \xrightarrow{\ L\ } A,\qquad
 L([e])=e_{12}+e_{23}+e_{34}-e_{14}.
\]
The oriented sum vanishes on all coboundaries. If $L([e])=0$, then $b=(0,e_{12},e_{12}+e_{23},e_{14})$ satisfies $db=e$. Varying $e_{34}$ alone gives surjectivity.

In the normalized case, set $g_1=g_2=g_3=0$ and $g_4=(0,0,0,t,0)$. Since $g_4\in N_1$, we have $e_{12}=e_{23}=e_{14}=0$. Moreover,
\[
 -g_4+(f(t),0,0,t,0)=(f(t),0,0,0,0),\qquad
 (f(t),0,0,t,0)\in N_3 .
\]
Thus $e_{34}=f(t)$. Proposition~\ref{prop:lift} gives $\delta_1(t)=f(t)$.
\end{proof}

Take $A=V=k$ and $f(t)=\lambda t$, and let $a,e,f_0,x,y$ denote the basis vectors for the five coordinates, in order.
Let $h=Ee+Ff_0+Xx+Yy$. If $\lambda t=0$, then all compatible lifts of the original coarse tuple are given by
\begin{equation}\label{eq:lifts}
 (h+sa+N_1,\ h+sa+N_2,\ h+sa+N_3,\ h+sa+tx+N_4),
 \qquad s\in k.
\end{equation}
Indeed, the increments along all four edges are zero, so the four added terms are equal. If $\lambda t\ne0$, there is no solution.

\begin{example}[Counting in a fixed ambient group]\label{ex:count}
Let $k=\mathbf F_p$ and retain the coarse kernels, the subgroups $A_S$ for nonempty subsets $S\subseteq I$, and the coordinates of Proposition~\ref{prop:four}. Since $A_i=0$, each fine kernel is uniquely determined by a linear map $\bar N_i\to ka$. In the order of the basis vectors shown in the table, record the coefficients of their images in the $a$ direction:
\[
\begin{array}{c|cccc}
 i&1&2&3&4\\ \hline
 \text{Basis of }\bar N_i&e,x&f_0,y&e,x&f_0,x+y\\
 \text{Coefficients}&E_1,X_1&F_2,Y_2&E_3,X_3&F_4,D_4 .
\end{array}
\]
For $13$, the two coarse kernels coincide; for $24$, their intersection is $kf_0$; and for all other pairs, their intersection is zero. Thus~\eqref{eq:facecondition} reduces to
\[
 (E_1,X_1)\ne(E_3,X_3),\qquad F_2\ne F_4 .
\]
For the normalized tuple, take $g_4=tx$ and $g_1=g_2=g_3=0$ to obtain
\[
 e_{14}=X_1ta,\qquad e_{34}=X_3ta,\qquad
 \delta_1(t)=(X_3-X_1)t.
\]
Fix $\lambda=X_3-X_1$. If $\lambda=0$, we must have $E_1\ne E_3$; if $\lambda\ne0$, then $E_1,E_3$ can be chosen independently and arbitrarily. Thus the number of labeled families of subgroups realizing $\lambda$ is
\[
 \begin{cases}
 p\,[p(p-1)]^2p^2=p^5(p-1)^2,&\lambda=0,\\
 p\cdot p^2\cdot p(p-1)\cdot p^2=p^6(p-1),&\lambda\ne0 .
 \end{cases}
\]
Over the field with two elements, these counts are $32$ and $64$, respectively. The count is not taken modulo automorphisms of the ambient group.
\end{example}

\subsection{Prescribed extensions and equivariant splittings}

\begin{proposition}\label{prop:ext}
Any extension $0\to D\xrightarrow{j}E\xrightarrow r V\to0$ of abelian groups can be realized as the extension induced in first cohomology by a subgroup arrangement with three labels, with all connecting homomorphisms zero. If the extension carries an action of a group $\Delta$ by automorphisms and $j,r$ are equivariant, the realization can be chosen to be equivariant.
\end{proposition}
\begin{proof}
For an abelian group $M$, consider the three maps on $M^2$ given by $(x,y)\mapsto y,x,x-y$, whose kernels are, respectively,
$M\oplus0,0\oplus M,\operatorname{diag} M$. We refer to the associated diagram as $\mathcal N_M$. The intersection of the three kernels is zero, and the sum of any two is $M^2$. By~\eqref{eq:top} and~\eqref{eq:glue},
\[
 H^i(\mathcal N_M)=0\quad(i\ne1),\qquad
 H^1(\mathcal N_M)\xrightarrow{\sim}M,\quad
 [(a,b,c)]\longmapsto c-b+a,
\]
where the triples represent cohomology classes as in~\eqref{eq:glue}. The last map is surjective, and $c-b+a=0$ holds precisely when $(b,a)$ is a common representative.

Set $G=E^2$, $A=j(D)^2$, and $p=r\oplus r$. Let $N_1,N_2,N_3$ be the three kernels in $E^2$. Intersecting them with $A$ gives the images of the two coordinate axes and the diagonal of $D$, respectively. For every subset $S\subseteq I$ with $|S|\ge2$, we have $A\cap N_S=A$. Thus there is a short exact sequence
\[
 0\to\mathcal N_D\xrightarrow{j\oplus j}
 \mathcal N_E\xrightarrow{r\oplus r}\mathcal N_V\to0 .
\]
The above identification is natural in $M$, so the original extension is recovered in first cohomology. Zero cohomology in degrees other than one means that all connecting homomorphisms vanish. The coordinatewise action preserves the three kernels and the above identification.
\end{proof}

When $D=V=C_2$, taking $E=C_2\oplus C_2$ or $C_4$ yields the same coarse arrangement, the same diagram of intersection subgroups, and the same connecting homomorphisms, but different first cohomology groups for the fine arrangements. Even when the middle group is the same, the extension classes can differ. For $V=C_m$, choose $e\in E$ such that $r(e)=1$. Then~\eqref{eq:extension} gives
\[
 me=j(d),\qquad [d]\in D/mD .
\]
Replacing $e$ by $e+j(a)$ changes $d$ to $d+ma$, so the extension splits if and only if $[d]=0$. For example, take $D=V=C_3$, $E=C_9$, and the projection modulo three. Setting $j(1)=3,6$ gives the classes $1,2\in C_3$, respectively.

\begin{example}\label{ex:equivariant}
Over $k=\mathbf F_2$, take $D=V=k$, $E=k^2$, $j(x)=(x,0)$, and $r(x,y)=y$. Let the generator $\sigma$ of the group of order two act trivially on $D,V$ and act on $E$ by $\sigma(x,y)=(x+y,y)$. For any linear section $s(y)=(cy,y)$,
\[
 \sigma s(y)-s(\sigma y)=(y,0).
\]
Thus this extension has no equivariant section. Comparing this action with the trivial action on $E$, Proposition~\ref{prop:ext} gives two families of subgroups with identical actions on the coarse arrangement and on the diagram of intersection subgroups, but whose extensions in first cohomology differ in whether they split equivariantly.
\end{example}

If the order of the finite group $\Delta$ is invertible in $k$, we can average a linear section $s$ of the equivariant surjection $r$ as in the proof of Maschke's theorem~\cite[proof of Theorem~4.1.1]{EGH}. This gives
\[
 s_0=|\Delta|^{-1}\sum_{\sigma\in\Delta}\sigma s\sigma^{-1},
 \qquad rs_0=1,\qquad \tau s_0\tau^{-1}=s_0\quad(\tau\in\Delta).
\]
Averaging need not preserve the equality of images in~\eqref{eq:facecondition}. For example, over a field of characteristic other than two, let the group of order two act trivially on $\bar G=k$ and by the sign character on $A=k$. Take $\bar N_1=\bar N_2=\bar G$, $A_1=A_2=0$, and $A_{12}=A$, and define the two graphs using $t_1=0$ and $t_2(v)=v$. Then
\[
 L_{12}=\{(-v,v):v\in k\},\qquad
 \ell_{12}(-v,v)=v.
\]
After averaging, both maps are zero, so the intersection of the sum of the two graphs with $A$ changes from $A$ to zero.

\end{document}